\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\f}{\mathfrak f}
\newcommand{\aaa}{\mathfrak a}
\newcommand{\pp}{\mathfrak p}
\newcommand{\N}{\mathrm N}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\e}{\mathrm e}
\hypersetup{pdftitle={Finite cancellation for ray class theta series}}
\title{Finite cancellation for ray class theta series}
\author{Thierry Coquand}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In earlier work on the Hasse norm theorem (hexagon:2612.11187)
we replaced a comparison of poles of zeta functions by a finite count.
We pursue the same constructive approach to a question in the
Langlands programme. How much arithmetic information suffices to
detect cuspidality? For the theta series of a ray class character
$\psi$ of an imaginary quadratic field, one column of a finite
table suffices. The cusp calculation uses only roots of unity,
but the search for a finite test leads to a bound for arbitrary
periodic weights. Let $A_r$ be the sum of $\psi$ over
ideals whose norms are at most $X$ and congruent to $r\bmod c$.
If conjugation changes $\psi$, lattice counting gives
$\sum_{r\bmod c}|A_r|\le Cc\sqrt X$. Otherwise the quadratic Hasse
norm theorem gives a progression on which every summand is one.
We return to the norm problem by showing how the prime coefficients
of a weight-one cusp form determine all rational norms from
$\mathbb Q(\sqrt[3]{2})$. Unit verifies parts of the finite argument.
\end{abstract}

\section{From representations of integers to theta series}

How many ways can we write a positive integer $n$ as $x^2+xy+6y^2$
with $x,y\in\Z$? A theta series records the answers for all $n$ at once.
For a positive definite integral quadratic form $Q$ in two variables put
\[
 \Theta_Q(q)=\sum_{x,y\in\Z}q^{Q(x,y)}
    =1+\sum_{n\ge1}r_Q(n)q^n,\qquad
 r_Q(n)=\#\{(x,y)\in\Z^2:Q(x,y)=n\}.
\]
Compare the two forms
\[
 Q_0(x,y)=x^2+xy+6y^2,\qquad Q_1(x,y)=2x^2+xy+3y^2 .
\]
Only $Q_0$ represents $1$, in the two ways $(1,0)$ and $(-1,0)$.
Only $Q_1$ represents $2$. Yet on the four pairs modulo two both
forms take three even values and one odd value. In fact for every
modulus $c$ and every residue $r$ the two congruences $Q_i(x,y)\equiv
r\bmod c$ have equally many solutions modulo $c$. Why should this
agreement matter when the numbers of integer solutions differ?

Consider the difference
\[
       \tfrac12(\Theta_{Q_0}(q)-\Theta_{Q_1}(q))=q-q^2-q^3+\cdots .
\]
Its constant term vanishes because the two origins cancel. This
explains its behaviour at $q=0$. What happens as $q$ approaches
a root of unity? Write $q=\exp(2\pi i z)$ with $\operatorname{Im}z>0$.
At $z=a/c+iy$ each $q^n$ has phase $\exp(2\pi i an/c)$, which
depends only on $n\bmod c$. The sums of these phases agree exactly
on a complete block of pairs modulo $c$. How much cancellation
survives when we keep only the pairs with $Q_i(x,y)\le X$?

For a weight-one modular form, vanishing at the cusp $a/c$ means
that the constant term in the Fourier expansion there is zero.
Section~\ref{cusps} explains why our error bound forces this at
every cusp. In this example the difference is a cusp form. Its
coefficients count ideals with weights given by a character, as
we shall see in Section~2.
\newpage
\subsection*{The arithmetic question}

In our constructive proof of the Hasse norm theorem \cite{norm},
we counted pairs of ideals up to one explicit bound. Can a single
finite table likewise decide vanishing at \emph{all} cusps?
For the series below the same test decides whether an induced
Galois representation is irreducible or splits into two characters.

Let $K$ be imaginary quadratic with ring of integers $\OO$ and
discriminant $d_K$. The norm $\N\aaa$ of a nonzero integral ideal
is the index $[\OO:\aaa]$. Fix a nonzero ideal $\f$. In the ray
class group $\Cl_\f(K)$ we identify ideals prime to $\f$ when their
quotient has a generator congruent to one locally modulo $\f$.
A character $\psi:\Cl_\f(K)\to\C^\times$ assigns a root of unity
to each class, multiplicatively. Its theta series is
\[
 f_\psi(z)=\sum_{\aaa+\f=\OO}\psi(\aaa)q^{\N\aaa}
          =\sum_{n\ge1} a_n q^n,\qquad q=\exp(2\pi i z).
\]
Here $a_n$ counts nonzero integral ideals of norm $n$ prime to $\f$,
with weight $\psi(\aaa)$.

Put $F=\N\f$ and $m_*=8F|d_K|$. Compare $\psi$ and $\psi^\sigma(B)=\psi(\overline B)$
on ideals prime to $F$, so both are defined even if $\f\ne\overline\f$.
For integers $c,X\ge1$ let $A_r(X;c)$ be the sum of $a_n$ for
$1\le n\le X$ with $n\equiv r\bmod c$.
\begin{theorem}\label{main}
If $\psi\ne\psi^\sigma$, then for weights $h:\Z/c\Z\to\C$,
\[
  \sup_{|h|\le1}\left|\sum_{r\bmod c} h(r)A_r(X;c)\right|
    =\sum_{r\bmod c}|A_r(X;c)|\le C c\sqrt X .
\]
If $\psi=\psi^\sigma$, every ideal of norm $1\bmod m_*$ has value
one and $A_1(X;m_*)\ge b X$ for all sufficiently large $X$.
The constants $C,b>0$ and the threshold are computable.
\end{theorem}
For the equality use the triangle inequality and take
$h(r)=\overline{A_r}/(|A_r|+\varepsilon)$, losing at most
$c\varepsilon$. We may choose the weight after seeing all the counts.

\paragraph{What is constructive?}
Theorem~\ref{main} and the finite test are constructive. We assume effective ideal
arithmetic, including the computation of ray class groups and their
representatives. We specify character values as powers of a fixed
root of unity of known order. Comparing two characters is then a
finite calculation with integers. Section~\ref{converse} shows how
to decide between the two cases by counting representations of
$1$ modulo $m_*$ in each ray class. The converse and the cubic norm test
use the constructive Hasse norm theorem \cite[Appendix~A]{norm}.

The finite test and the estimates are independent of modularity and
reciprocity. In Section~\ref{cusps} we assume the transformation law
for theta series to interpret the test as a criterion for cuspidality.
For its Galois interpretation we invoke Artin reciprocity and the
class field existence theorem. Section~8 specifies what Unit verifies.

\paragraph{The lattice of a class.}
Choose an integral ideal $I$ prime to $\f$ in each ray class and put
\[
 Q_I(x)=\frac{\N(x)}{\N I},\qquad S_I=\{x\in I:x\equiv1\bmod\f\}.
\]
Here $\N(x)=x\bar x$. The form is positive definite and integral on
$I$, since $(x)I^{-1}$ is integral for $0\ne x\in I$. By the Chinese
remainder theorem $S_I$ is one coset of $I\cap\f=\f I$.
For $x\ne0$ in this coset, $\aaa=(x)I^{-1}$ is prime to $\f$,
has norm $Q_I(x)$ and ray class $[I]^{-1}$. Conversely every such
$\aaa$ gives $\aaa I=(x)$ with $x\equiv1\bmod\f$. The choices of $x$
form one free orbit under the units congruent to one modulo $\f$.
Write $w$ for their number.

\newpage
\section{Equal residue counts}

Let $P_{I,r}(X;c)$ count $x\in S_I$ with $Q_I(x)\le X$ and
$Q_I(x)\equiv r\bmod c$. In this section and the next assume
$\psi\ne\psi^\sigma$. The correspondence in Section~1 gives
\begin{equation}\label{weight}
      w A_r(X;c)=\sum_{[I]}\psi(I)^{-1}P_{I,r}(X;c).
\end{equation}
If $\f=\OO$, the origins at $r=0$ cancel since $\psi$ is nontrivial.

If $I$ and $I'$ represent the same ray class, choose $\alpha$ with
$I'=\alpha I$ and $\alpha\equiv1$ locally modulo $\f$.
Multiplication by $\alpha$ identifies $S_I$ with $S_{I'}$, since
$\alpha$ and $\alpha^{-1}$ preserve the local congruences.
Also $Q_{I'}(\alpha x)=Q_I(x)$.

For an integral ideal $B_0$ prime to $F$ put
$R=[B_0][\overline B_0]^{-1}$ and $\lambda=\psi(R)$. By integrality
$Q_I\bmod c$ is well defined on the $c^2$ classes of $S_I$ modulo $c\f I$.

\begin{lemma}\label{pair}
If $[J]=[I]R$, there is a bijection
$S_J/c\f J\to S_I/c\f I$ preserving the normalized norm modulo $c$.
It works also when $c$ and $F$ have common factors.
\end{lemma}
\begin{proof}
First replace $B_0$ by an integral ideal $B$ of the same ray class
modulo $F\OO$ and prime to $cF$. Here is an explicit choice.
Take $D=l\overline B_0$ with $l>0$ and $l\N B_0\equiv1\bmod F$,
so that $D$ represents the inverse class modulo $F\OO$. Choose
$\beta\in D$ congruent to one modulo $F\OO$ and outside $\pp D$
for every prime ideal $\pp$ above a rational prime dividing $c$ but not $F$.
These are simultaneous finite residue choices in $D$, since
$D/FD\simeq\OO/F\OO$ and each $D/\pp D$ has $\N\pp>1$ elements.
Choose $\beta\ne0$, adding an element of the common modulus if
necessary. Then $B=(\beta)D^{-1}$ works. Conjugation preserves
$F\OO$, so $[B][\overline B]^{-1}=R$ modulo $\f$.

Put $m=\N B$ and choose $k>0$ with $n=km\equiv1\bmod cF$.
Use the representative
\[
       J=k B^2 I\subseteq I,\qquad
       [I:J]=n^2,\qquad Q_I(x)=n^2Q_J(x)\quad(x\in J).
\]
Indeed $B\overline B=(m)$, hence $kB^2=(n)B/\overline B$,
and $(n)$ is ray principal. The index gives $n^2 I\subseteq J$.
Inclusion induces the desired map. Its inverse is multiplication
by $n^2$, which sends $c\f I$ into $c\f J$ and preserves the
congruence to one. Both composites are the identity because
$n^2-1\in cF\Z$ and $F\OO\subseteq\f$. The displayed identity
gives preservation of residues. Transport by a principal ray
generator returns to any chosen $J$.
\end{proof}

\paragraph{Exact cancellation on a complete table.}
Let $H_{I,r}$ be the number of the $c^2$ residue classes with
value $r$. The lemma says $H_{J,r}=H_{I,r}$. Thus for every $r$,
\[
   \sum_{[I]}\psi(I)^{-1}H_{I,r}
   =\lambda^{-1}\sum_{[I]}\psi(I)^{-1}H_{I,r}.
\]
Fix $B_0$ with $\lambda\ne1$ for Section~3. These sums then vanish for every $r$.

\paragraph{The example of discriminant $-23$.}
Take $\f=\OO=\Z[\tau]$ with $\tau=(1+\sqrt{-23})/2$.
Since $\tau^2=\tau-6$, $P=(2,\tau)$ has index two.
Thus the forms of Section~1 are $Q_0(x,y)=\N(x+y\tau)$ and
$Q_1(x,y)=\N(2x+y\tau)/2$.
The conjugate ideal $\bar P$ gives the same counts as $P$.
The three reduced forms in Section~\ref{cubic} give the three
classes $[\OO],[P],[\bar P]$. Taking $B_0=P$ gives $R=[P]^2$,
which cycles the three classes. Lemma~\ref{pair} proves the promised
equality of their complete tables for every $c$.

For either nontrivial character the two nonprincipal weights sum
to $-1$. Each ideal has two choices of generator after multiplication
by the appropriate representative, since the units are $\pm1$.
Consequently $2f_\psi(z)=\Theta_{Q_0}(q)-\Theta_{Q_1}(q)$.
\newpage
\section{An integer bound by slicing ellipses}

The ideal used to match residues could be very large. We now make a
second choice, once and for all, and use it for the size estimate.
Choose $k_0>0$ with $n=k_0\N B_0\equiv1\bmod F$ and put
$J=k_0 B_0^2 I$. Again $[J]=[I]R$ and $[I:J]=n^2$. This time $n$
is fixed and may share factors with $c$.

In an integral basis of $I$, write $Q_I(u,v)=a u^2+buv+d v^2$.
Choose an integer $H_I$ such that
$\max(u^2,v^2)\le H_I^2 Q_I(u,v)$. For example $H_I=2\max(a,d)$
works by completing the square and using $4ad-b^2\ge1$.

\begin{proposition}\label{finite}
For integers $s\ge1$ and $1\le X\le s^2$, put
$D_I=\sum_{r\bmod c}|P_{I,r}(X;c)-P_{J,r}(X;c)|$. Then
\[
  D_I\le 2c^2 n^2 F+4cn H_I s,\qquad
  D_I\le 2(2nH_I s+1)^2 .
\]
\end{proposition}
\begin{proof}
Pair the $c^2$ residue classes by Lemma~\ref{pair}. Fix one pair,
say $x+c\f I$ and $y+c\f J$. Multiply the first set by $n$.
Both counts are now taken in the same ellipse $Q_I\le n^2X$,
on the translates
\[
             nx+cn\f I,\qquad y+c\f J.
\]
We retain the residue label assigned \emph{before} this scaling.
No division by $n$ modulo $c$ is involved. Both sublattices have
index $c^2n^2F$ in $I$. They contain $hI$ for $h=cn^2F$,
since $n^2 I\subseteq J$. Thus each translate consists of
$h^2/(c^2n^2F)=n^2F$ translates of $hI$. Pair these in any order.

How much can the count change between two translates of $h\Z^2$?
The ellipse lies in the square of radius $L=nH_I s$. Change the
first residue coordinate, keeping the second fixed. Each horizontal
slice is an interval. The numbers of integers in it in two given
residue classes differ by at most one. There are at most $1+2L/h$
eligible rows. Change the second coordinate using vertical slices.
The difference is at most $2+4L/h$. Summing over the $c^2 n^2 F$
pairs gives the first estimate. Bounding each of the two full counts
by the number of points of the square gives the second.
\end{proof}

\begin{proof}[Proof of the bound in Theorem~\ref{main}]
Take $s=\lceil\sqrt X\rceil$. Use the first bound for $c\le s$ and
the second for $c>s$. Thus $D_I\le C_I cs$ with
$C_I=2n^2 F+4nH_I+2(2nH_I+1)^2$. Reindexing~\eqref{weight} by
$[I]\mapsto[I]R$ gives
\[
 w(1-\lambda)A_r(X;c)
 =\sum_{[I]}\psi(I)^{-1}\big(P_{I,r}(X;c)-P_{J,r}(X;c)\big).
\]
Since $s\le2\sqrt X$, take $C=2\sum C_I/(w|1-\lambda|)$.
\end{proof}

\paragraph{Why use two different ideals?}
Take $\omega^2+\omega+1=0$ in the Eisenstein integers,
$\f=6\OO$, $F=36$ and $c=14$. For the fixed comparison take
$B_0=(1+3\omega)$ of norm $7$ and $k_0=31$. Then $n=217$
is $1$ modulo $36$ but is not invertible modulo $14$.
For Lemma~\ref{pair} take $B=(1-33\omega)$, whose displayed generator is
congruent to $1+3\omega$ modulo $36$. Its norm is $1123$, and
$355\cdot1123=1+791\cdot504$. This works even though $c$ and $F$
share the prime $2$.

For each of the three shifted lattices of Section~\ref{cubic} the $196$ labels
give $52$ occurrences of $7$, $24$ of each other odd residue and
none of any even residue. All norms are odd. Modulo $7$ the norm
is a product of two independent linear coordinates, with $13$ pairs
giving zero and six giving each nonzero value. Each pair has four
lifts to the shifted table modulo $14$.

\paragraph{Relative size of the error.}
Let $B(X)$ count the ideals in Theorem~\ref{main} without weights.
Choose $\alpha\in\OO\setminus\Z$ and put $T=1+F(1+|\alpha|)$.
For $X\ge T^2$, the elements $1+F(i+j\alpha)$ with integers
$0\le i,j\le\sqrt X/T$ are distinct, nonzero and congruent to
one modulo $\f$, with norm at most $X$. At most $w$ generate the
same ideal. Thus $B(X)\ge X/(wT^2)$ and
$\sum_r |A_r(X;c)|/B(X)\le CwT^2 c/\sqrt X$.
The relative error tends to zero whenever $c=o(\sqrt X)$.
\newpage
\subsection*{What changes in higher rank?}

There is a way to separate the two questions even further. Suppose
we already know how close the \emph{total} counts are. How much
can we lose by subdividing both lists according to a residue?

\begin{proposition}\label{rank}
Let $E\subset\Z^d$ be finite, $d\ge1$, with every nonempty slice
parallel to a coordinate axis an interval of integers. Write $L_i(E)$
for the number of such slices parallel to axis $i$. Label the points
of $\Z^d$ by a function on $(\Z/c\Z)^d$ with values in a finite set.
Write $P_r(E)$ for the number of points of $E$ labelled $r$ and
$H_r$ for the number with this label in one complete residue table.
Then
\[
   \sum_r\left|P_r(E)-\frac{|E|}{c^d}H_r\right|
   \le \frac c2\sum_{i=1}^d L_i(E).
\]
\end{proposition}
\begin{proof}
First keep all $c^d$ residues separate. Let $p(a)$ count points
of $E$ of residue $a$ and let $U_i$ average an array over its
$i$th coordinate, holding the others fixed. On a slice of
$kc+t$ points, $0\le t<c$, there are $t$ counts of $k+1$ and
$c-t$ counts of $k$. Their total absolute deviation from $k+t/c$ is
\[
          t(1-t/c)+(c-t)t/c=2t(c-t)/c\le c/2 .
\]
Adding the lines gives $\|p-U_i p\|_1\le c L_i(E)/2$. Each average
contracts the sum of absolute values. Hence
\[
 \|p-U_1\cdots U_d p\|_1
 \le\sum_{i=1}^d\|U_1\cdots U_{i-1}(p-U_i p)\|_1
 \le \frac c2\sum_i L_i(E).
\]
The final array is constant with value $|E|/c^d$. Grouping the
entries by label can only decrease the left hand side.
\end{proof}

The factor $c/2$ is attained on a single interval of $c/2$ points
when $d=1$, $c$ is even and the labels are the residues themselves.
Two regions $E,E'$ can use different coordinates and different
labellings. If their complete tables have the same counts $H_r$, then
\[
 \sum_r |P_r(E)-P'_r(E')|
 \le \big||E|-|E'|\big|+\frac c2\sum_i\big(L_i(E)+L_i(E')\big).
\]
For example, take two fixed positive definite quadratic forms on
shifted lattices, with integral coefficients in the respective
lattice coordinates. Use the regions where the values are at most
$X$ and label by the values modulo $c$. Each region lies in a box
of side $O(\sqrt X)$ and has interval slices. Thus a bound
$O(X^{(d-1)/2})$ for the difference of the totals gives
$O(cX^{(d-1)/2})$ for the sum above whenever the tables match.

\paragraph{Comparing the totals.}
Suppose the two totals count points of a common region $E_0$
on cosets of two sublattices of $\Z^d$ of the same fixed index $t$.
Each sublattice contains $t\Z^d$. Label by membership in the
respective coset, using just zero and one. Each table modulo $t$
has $t^{d-1}$ ones. Apply the comparison above to $E_0$ twice,
with these two labellings. The left side is twice the difference
of the totals in absolute value, so the latter is at most
$(t/2)\sum_i L_i(E_0)$. This gives the required bound when $E_0$
has interval slices and lies in a box of side $O(\sqrt X)$.

In the binary case take $E_0$ to be the points of $I$ in
$Q_I\le n^2 X$, and use $nS_I$ and $S_J$ with $t=n^2 F$.
This proves the upper bound another way. We need common
coordinates only for the totals. Lemma~\ref{pair} handles the
subdivision by residues in the original coordinates.
\newpage
\section{The converse from the Hasse norm theorem}\label{converse}

To make the character cancel we used the translations by
$R=[B][\overline B]^{-1}$. Can the norm distinguish two classes
which these translations cannot connect? Put
\[
 \mathcal R=\{[B][\overline B]^{-1}:B\text{ prime to } F\}
               \subseteq\Cl_\f(K).
\]
This is a subgroup. One may take integral ideals throughout, since
multiplication by a rational integer prime to $F$ clears the
denominators of a fractional ideal prime to $F$ and leaves the ratio
unchanged. All ideals in this definition are prime to both $\f$
and $\overline\f$.

\begin{lemma}\label{principal}
Let $\aaa$ be a fractional ideal prime to $m_*=8F|d_K|$.
If $\N\aaa\equiv1\bmod m_*$, then $[\aaa]\in\mathcal R$.
For a rational norm the congruence is read by inverting its denominator.
\end{lemma}
\begin{proof}
Put $b=\N\aaa>0$. We first solve $x\bar x=b$ in $K^\times$,
then arrange the congruences on $x$.

At a prime $p\mid m_*$ put $e=v_p(F)$. There is a scalar
$z_p\in\Z_p^\times$ with $z_p^2=b$ and
$z_p\equiv1\bmod p^{\max(1,e)}$. Indeed $v_p(b-1)\ge\max(1,e)$
for odd $p$, and $v_2(b-1)\ge e+3$ at $2$. Hensel's lemma at
$1$ gives $v_p(z_p-1)\ge v_p(b-1)-v_p(2)$, taking $z_p=1$ if
$b=1$. The norm of this scalar in $K\otimes\Q_p$ is $b$.

All ramified primes have been covered. At any remaining inert prime
$v_p(b)$ is even by ideal factorisation, and every unit is a norm
in the unramified quadratic extension. At a split prime the norm is
multiplication of two coordinates. Positivity settles the real place.
The Hasse norm theorem for $K/\Q$ now gives $x$.
For a proof by finite counting see \cite[Appendix~A]{norm}, which
includes degree two.

We want $x$ close to $z_p$ simultaneously for $p\mid m_*$.
In $K\otimes\Q_p$ the element $u=z_p/x$ has norm one.
Write $u=t_p/\overline{t_p}$. For this instance of Hilbert 90
the two candidates for $t_p$ are
\[
                1+u,\qquad \sqrt{d_K}(1-u).
\]
Both satisfy $t_p=u\overline{t_p}$. Since
$\N(1+u)+\N(1-u)=4$, at least one of the two norms in this sum has
valuation at most $v_p(4)$. Computing them to absolute precision
$p^{v_p(4)+1}$ detects an invertible candidate even in the split algebra.

Write $\OO_p=\OO\otimes\Z_p$ and $j_p=\max(1,v_p(F))$.
Choose $t\in K^\times$ so that $t/t_p\in1+p^{j_p}\OO_p$
at each $p\mid m_*$. This is weak approximation, obtained by clearing
denominators and imposing finitely many congruences in an integral
basis. Put $y=xt/\bar t$. We have
\[
       \N(y)=b,\qquad
       \frac{y}{z_p}=\frac{t/t_p}{\overline{t/t_p}}
                      \in1+p^{j_p}\OO_p .
\]
Thus $y$ is a unit above $m_*$ and $y\equiv1$ locally
modulo $\f$, since $F\OO\subseteq\f$.

The fractional ideal $\aaa/(y)$ has norm one. At inert and ramified
primes its exponents vanish. At a split pair they are opposite.
Taking the positive exponents gives an integral ideal $B$ prime to
$m_*$ with $\aaa/(y)=B/\overline B$. The factor $(y)$ is ray
principal, as required.
\end{proof}

\paragraph{Relation to the principal genus theorem.}
For $\f=\OO$, conjugation inverts ideal classes, so $\mathcal R$
is the subgroup of squares. The lemma then says that the congruence
on the norm forces the ideal class to be a square. Hasse treats
ray classes with compatible moduli in the two fields in his
\emph{Bericht}, Part~Ia, pp.~304--310, as explained by Lemmermeyer
\cite[\S11, Theorem~2]{genus}. Here we fix $\f$, possibly different
from $\overline\f$, and choose a sufficient modulus over $\Q$.
We do not require the least such modulus.
\newpage
\subsection*{One table decides the question}

Take $c=m_*$ and use the counts $H_{I,r}$ of Section~2.
The column $r=1$ has a particularly simple description.

\begin{proposition}\label{column}
For every ray class $[I]$ we have
\[
 H_{I,1}=
 \begin{cases}
 H_{\OO,1}&[I]\in\mathcal R,\\
 0 &[I]\notin\mathcal R .
 \end{cases}
 \qquad H_{\OO,1}\ge1 .
\]
Consequently the finite sum $\sum_{[I]}\psi(I)^{-1}H_{I,1}$ is
zero if $\psi\ne\psi^\sigma$ and is $|\mathcal R|H_{\OO,1}$
if $\psi=\psi^\sigma$.
\end{proposition}
\begin{proof}
If $H_{I,1}>0$, take a representative $x\in S_I$ with
$Q_I(x)\equiv1\bmod m_*$. It is nonzero. The integral ideal
$\aaa=(x)I^{-1}$ has this norm, hence is prime to $m_*$.
Lemma~\ref{principal} puts $[I]^{-1}=[\aaa]$ in $\mathcal R$.
Conversely, for $[I]\in\mathcal R$, Lemma~\ref{pair} identifies the
whole table with that of $\OO$, where $x=1$ supplies a label.
Now $\psi$ is trivial on $\mathcal R$ exactly when
$\psi=\psi^\sigma$. Otherwise translation by an element on which
$\psi$ differs from one makes the sum zero.
\end{proof}

\paragraph{Which classes have identical tables?}
More generally, $[J][I]^{-1}\in\mathcal R$ if and only if $I,J$
have identical tables of counts for every $c$. One direction is
Lemma~\ref{pair}. For the other, it suffices to share a single unit
residue at $m_*$. Indeed the corresponding ideals $(x)I^{-1}$
and $(y)J^{-1}$ have norms congruent to the same unit, so their
quotient satisfies Lemma~\ref{principal}. Each table has a unit
residue. By the Chinese remainder theorem choose $x\in S_I$
outside $\pp I$ for every $\pp\mid m_*$ with $\pp\nmid\f$.
Then $(x)I^{-1}$ is prime to $m_*$, as required.

\begin{proof}[Proof of the converse in Theorem~\ref{main}]
Suppose $\psi=\psi^\sigma$. In fact, for any two integral ideals
whose norms are congruent to the same unit modulo $m_*$, applying
Lemma~\ref{principal} to their quotient gives the same character
value. In particular every term of $A_1(X;m_*)$ is one.

Repeat the square count of Section~3 with $m_*$ in place of $F$.
For $\alpha\in\OO\setminus\Z$ put $T_*=1+m_*(1+|\alpha|)$.
The elements $1+m_*(i+j\alpha)$ in that count have norm congruent
to one modulo $m_*$. Therefore
\[
       A_1(X;m_*)\ge X/(wT_*^2) \qquad (X\ge T_*^2).
\]
The square bounds of Section~3 also give $O(X)$ for the total
number of ideals by summing over the finitely many classes.
\end{proof}

\paragraph{Why a progression matters.}
For a nontrivial character, summing the ray class estimates of
Gun, Ramar\'e and Sivaraman \cite[Theorem~1]{grs} against $\psi$
gives $O(\sqrt X)$ at $c=1$, even in the invariant case.
Take $K=\Q(\sqrt{-5})$ and $\f=\OO$. The two reduced forms of
discriminant $-20$ are
\[
              x^2+5y^2,\qquad 2x^2+2xy+3y^2 .
\]
The nontrivial class character is invariant since conjugation
inverts ideal classes. Here even $c=5$ suffices. The forms reduce to
$x^2$ and $2(x+3y)^2$ modulo five, so their counts at residue one
are $10$ and $0$. Only principal ideals contribute to $A_1(X;5)$.
\newpage
\section{What does vanishing at a cusp mean?}\label{cusps}

Write $\e(z)=\exp(2\pi i z)$, $q=\e(z)$ and
\[
 f_\psi(z)=\sum_{\aaa+\f=\OO}\psi(\aaa)q^{\N\aaa}
          =\sum_{n\ge1}a_n q^n ,
\]
summing over nonzero integral ideals. The square bounds give absolute
and locally uniform convergence in the upper half-plane. As $z=iY$
goes to infinity, $q$ goes to zero. Our series vanishes there simply
because it has no constant term. This tells us nothing about $\psi$.

\paragraph{Other ways of going to infinity.}
A cusp of a congruence group is an orbit in $\Q\cup\{\infty\}$.
For a reduced fraction $a/c$ with $c>0$, choose $b,d\in\Z$ with
$ad-bc=1$. The change of variable $\gamma z=(az+b)/(cz+d)$ takes
$\infty$ to $a/c$. For weight one the function to examine is
\[
        (f|_1\gamma)(z)=\frac{f(\gamma z)}{cz+d}.
\]
For a modular form this has a Fourier expansion at infinity, using
a suitable period. A cusp form has zero constant term in every such
expansion, including the original one. Substituting
$z=-d/c+i/(c^2y)$ gives the exact identity
\[
     y f(a/c+iy)=\frac{i}{c}(f|_1\gamma)(-d/c+i/(c^2y)).
\]
Thus a nonzero constant term here would produce growth of order
$1/y$. Why should our coefficients prevent it?

\paragraph{The arithmetic at the cusp.}
At $a/c+iy$ each coefficient $a_n$ acquires the factor
$\e(an/c)e^{-2\pi ny}$. The first factor sees only $n\bmod c$.
If $\psi\ne\psi^\sigma$, Theorem~\ref{main} bounds the resulting
partial sums before damping by $Cc\sqrt X$. Summation by parts gives
\[
 |f_\psi(a/c+u+iy)|\le
 2\pi Cc (|u|+y)\int_0^\infty \sqrt t\,e^{-2\pi yt}\,dt .
\]
At $u=0$ this is $O_c(y^{-1/2})$, so $y f_\psi(a/c+iy)\to0$.
More generally, for $a/c+u+iy=\gamma(v+iY)$ and bounded $v$,
$y=Y/|c(v+iY)+d|^2$ and $|u|/y=|cv+d|/(cY)$. Thus
$(f_\psi|_1\gamma)(v+iY)=O_\gamma(Y^{-1/2})$ uniformly on a
period. Once the modular transformation law gives periodicity,
this makes the singularity in the local parameter removable with
value zero.

\paragraph{How a progression prevents vanishing.}
Suppose $\psi=\psi^\sigma$. With $m=m_*$ and $Y\ge T_*^2$ integral,
finite Fourier inversion selects just the progression of Section~4,
\[
 \frac1{mY}\sum_{a\bmod m}\e(-a/m)f_\psi(a/m+i/Y)
   =\frac1Y\sum_{\N\aaa\equiv1\bmod m}e^{-2\pi\N\aaa/Y}
   \ge \frac{e^{-2\pi}}{wT_*^2}.
\]
Indeed all terms on the right are positive and we keep those with
norm at most $Y$. For a cusp form each term on the left, including
the factor $1/Y$, would tend to zero. Even adding a constant to
$f_\psi$ leaves the average unchanged.
\newpage
\subsection*{Why cuspidality matters for reciprocity}

At an unramified prime, abelian reciprocity identifies the value of a
one-dimensional Galois character on Frobenius with the value of an
ideal character on the prime. For $\mathrm{GL}_2$ the Langlands programme asks for
the trace of a two-dimensional representation as a Hecke eigenvalue.
When do we get genuinely two-dimensional information?

\paragraph{The three arithmetic tests.}
The following are equivalent.
\begin{enumerate}
\item Some ideal $B$ prime to $F$ satisfies $\psi(B)\ne\psi(\bar B)$.
\item At $c=m_*$ the column at residue one satisfies
$\sum_{[I]}\psi(I)^{-1}H_{I,1}=0$.
\item For a computable $C$ and every $c,X\ge1$ we have
$\sum_{r\bmod c}|A_r(X;c)|\le Cc\sqrt X$.
\end{enumerate}
Proposition~\ref{column} gives the first equivalence. By
Theorem~\ref{main} the estimate holds in the first case and fails
at $c=m_*$ in the other. Both characters can be read on
$\Cl_{F\OO}(K)$.

\paragraph{The Galois side.}
Artin reciprocity and the existence theorem identify $\psi$ with a
character $\chi$ of $G_K=\operatorname{Gal}(\overline{\Q}/K)$,
compatibly with conjugation. Induction gives
\[
 \rho=\operatorname{Ind}_{G_K}^{G_\Q}\chi,\qquad
 \rho(g)=\begin{pmatrix}\chi(g)&0\\0&\chi^\sigma(g)\end{pmatrix}
 \quad(g\in G_K),\qquad
 \rho(\sigma)=\begin{pmatrix}0&1\\1&0\end{pmatrix},
\]
where $\sigma$ is complex conjugation. If the characters differ,
the only $G_K$-stable lines are the two axes and $\sigma$ exchanges
them. Thus $\rho$ is irreducible. If they agree, the two diagonals
spanned by $(1,1)$ and $(1,-1)$ are stable under all of $G_\Q$.

\paragraph{The automorphic side.}
In this quadratic induction the two characters in the reducible
case give an Eisenstein series. In the irreducible case we get a
cuspidal representation of $\mathrm{GL}_2$ of weight one
\cite[\S4.2]{harris}. Thus the same inequality of characters that
prevents an invariant line also forces every constant term to
vanish. The argument on the preceding page explains this vanishing
directly from the coefficients. The modular law is a separate input.

\paragraph{How the local polynomials agree.}
By Section~1, for $n>0$ the weighted count of shifted points of
norm $n$ is $w a_n$. For a rational prime $p$, put $\epsilon_p=\psi(P)\psi(P')$ if
two allowed primes $P,P'$ have norm $p$, and
$\epsilon_p=-\psi((p))$ if $p$ is inert and $(p)$ is allowed.
Otherwise put $\epsilon_p=0$. Counting ideals gives, for $n>0$,
\[
 a_pa_n=a_{pn}+\epsilon_pa_{n/p},\qquad
 (1-a_pT+\epsilon_pT^2)\sum_{j\ge0}a_{p^j}T^j=1 ,
\]
with $a_{n/p}=0$ if $p\nmid n$. Indeed the lists of multiples of
$P$ and $P'$ overlap on the multiples of $PP'$. In the inert case
removing $(p)$ leaves norm $n/p$. A single allowed divisor of norm
$p$ gives one list, and with no divisor the list is empty.

For $p\nmid Fd_K$ the polynomial is $\det(1-T\rho(\operatorname{Fr}_p))$.
At a split prime the entries are $\psi(P),\psi(P')$ on the diagonal.
At an inert prime arithmetic Frobenius swaps the axes and its square
acts by $\psi((p))$. An imprimitive modulus can omit factors at the
excluded primes. See also Kani \cite{kani}, Ehlen \cite[Theorem~1.1]{ehlen}
and Darmon et al.\ \cite[\S2]{dh}.
\newpage
\section{What the abelian quotient misses}\label{cubic}

\paragraph{Three columns.}
For $K=\Q(\sqrt{-3})$ and $\f=6\OO$, use $\omega^2+\omega+1=0$.
The ring $\Z[\omega]$ is Euclidean, and its six units represent the
six units modulo $3$. After division by ideal generators, normalise
the shifts to be one modulo $3$. The three nonzero residues modulo
$2$ then give $1,1+3\omega,-2-3\omega$ modulo $6\OO$. The form is
$x^2-xy+y^2$. For $K=\Q(\sqrt{-23})$ and $\f=\OO$, the three
reduced forms are
\[
       x^2+xy+6y^2,\qquad 2x^2+xy+3y^2,\qquad 2x^2-xy+3y^2 .
\]
Including discriminant $-20$ from Section~4, enumeration of the
$m_*^2$ pairs for each class gives
\[
\begin{array}{c|r|r|c}
d_K & F & m_* & (H_{I,1})_{[I]}\\ \hline
 -20 & 1 & 160 & (640,0)\\
 -23 & 1 & 184 & (184,184,184)\\
 -3 & 36 & 864 & (5184,5184,5184)
\end{array}
\]
For a nontrivial character the weighted sum is $640$ at
discriminant $-20$. In the other two cases it is zero since the
three character values sum to zero. At discriminant $-23$ the counts
at the \emph{integer} one are $2,0,0$.

\paragraph{From a cyclic group to $S_3$.}
For the last row, with $d_K=-3$, put
\[
 t=\sqrt[3]2,\qquad L=\Q(t),\qquad K=\Q(\omega),\qquad E=K(t).
\]
The cubic is Eisenstein at $2$, and $L$ is real. Hence its splitting
field $E$ has degree six over $\Q$. The automorphism $t\mapsto\omega t$
generates the cyclic group over $K$. Complex conjugation inverts this
generator, giving $S_3$ over $\Q$.

The character of this cyclic cubic extension sends $s$ to $s(t)/t$.
To identify the corresponding ray character, choose the generator
$\pi$ of a prime $\pp\nmid6$ with $\pi\equiv1\bmod3$. Cubic
reciprocity applied to the primary primes $2,-\pi$ gives
\[
 \frac{\operatorname{Fr}_{\pp}(t)}t
   =\left(\frac{2}{-\pi}\right)_3
   =\left(\frac{-\pi}{2}\right)_3\equiv\pi\pmod{2\OO}.
\]
Indeed the first symbol reduces to $2^{(\N\pp-1)/3}$ at $\pp$,
and the second has exponent $(4-1)/3=1$ at $2$. Thus $\psi(\pp)$
is the unique cube root of unity reducing to $\pi$ modulo two \cite{booher}.
Conjugation inverts this character of order three, so
$\psi^\sigma=\psi^{-1}\ne\psi$. This is precisely why the
constant terms vanish at every cusp by Section~5.

Inducing to $S_3$ gives the permutation representation on
$t,\omega t,\omega^2t$ with the constant line removed. On the
remaining plane a three-cycle has eigenvalues $\omega,\omega^2$,
exchanged by conjugation. For $p>3$ Frobenius fixes precisely the
roots in $\mathbb F_p$ among the three in $\overline{\mathbb F}_p$.
Thus $a_p=\#\{x\in\mathbb F_p:x^3=2\}-1$.
\[
\begin{array}{c|c|c|r|c}
 \operatorname{Fr}_p &\text{roots in }\mathbb F_p&\text{sign}&a_p&
 \text{example}\\ \hline
 \text{identity}&3&+1&2&31\\
 \text{transposition}&1&-1&0&5\\
 \text{three-cycle}&0&+1&-1&7
\end{array}
\]
Every one-dimensional character of $S_3$ factors through the sign.
It therefore gives the same answer at $7$ and $31$.
\newpage
\subsection*{A Fourier coefficient answers a norm question}

For the character just constructed the weight-one form of level
$108$ has the familiar expansion \cite{cubic,rouse}
\[
 f_\psi(z)=\eta(6z)\eta(18z)
 =q\prod_{j\ge1}(1-q^{6j})(1-q^{18j})
 =q-q^7-q^{13}-q^{19}+q^{25}+2q^{31}+\cdots .
\]
The product lets us compute $a_p$ without finding a single root
modulo $p$. What does the difference between $a_7=-1$ and
$a_{31}=2$ tell us about norms?

\begin{proposition}\label{cubicnorm}
For every prime $p>3$ we have
\[
 a_p\ne-1
 \quad\Longleftrightarrow\quad
 X^3-2\text{ has a root modulo }p
 \quad\Longleftrightarrow\quad
 p\in\N_{L/\Q}(L^\times).
\]
Thus $a_p$ decides whether
$x^3+2y^3+4z^3-6xyz=p$ has a solution in $\Q^3$.
\end{proposition}
\begin{proof}
The first equivalence is the trace calculation. The polynomial in
$x,y,z$ is the norm of $x+yt+zt^2$. At $p$, a root modulo $p$ is
simple and lifts, giving a factor $\Q_p$ in $L\otimes\Q_p$. The
product norm is then surjective. Without a root the cubic is
irreducible modulo $p$ and gives an unramified cubic field. Every
norm then has valuation divisible by three, which excludes $p$.

Suppose there is a root. At any other finite prime away from $2,3$,
the extension is unramified since the polynomial discriminant is
$-108$, and units are local norms. At infinity there is a real
factor. At $2$ the odd integer $p$ is a cube by Hensel's lemma,
hence the norm of a scalar. At $3$ choose $j$ with
$p\equiv2^j\bmod9$, since $2$ generates $(\Z/9\Z)^\times$.
Every element of $1+9\Z_3$ is a cube. Indeed
\[
          (1+3u)^3=1+9(u+3u^2+3u^3)
\]
and $u+3u^2+3u^3$ reduces to $u$ modulo three, so Hensel's lemma
solves for $u$ with any prescribed value of this polynomial in
$\Z_3$. Since $\N_{L/\Q}(t)=2$, this proves the last local test.

The field $L/\Q$ is not Galois. Extend the local solutions to $K$.
Since $L\otimes_\Q K=E$, they solve the local norm problem for the
cyclic cubic $E/K$. Apply the Hasse norm theorem \cite[Appendix~A]{norm}
to obtain $u\in E^\times$ of norm $p$ over $K$. Put
$v=\N_{E/L}(u)$. By transitivity,
\[
       \N_{L/\Q}(v)=\N_{K/\Q}(p)=p^2,\qquad
       \N_{L/\Q}(p/v)=p^3/p^2=p . \qedhere
\]
\end{proof}

Thus $7$ is excluded, whereas $\N_{L/\Q}(1+t-t^2)=5$ and
$\N_{L/\Q}(3+t^2)=31$. In fact the table determines the entire norm group. For
$b\in\Q^\times$ one has
\[
 b\in\N_{L/\Q}(L^\times)
 \quad\Longleftrightarrow\quad
 3\mid v_p(b)\quad\text{for every }p>3\text{ with }a_p=-1.
\]
Necessity follows at the unramified cubic primes. For sufficiency
factor $b$, use the proposition, and recall that $2,3$ are the norms
of $t,1+t$ and that every rational cube is a norm.

For $1\le b\le10\,000$ the accompanying Python script finds
$5\,119$ solutions with $|x|,|y|,|z|\le22$, one for each admissible
$b$. For each of the other $4\,881$ integers it exhibits an obstructing prime.

\paragraph{Two questions.}
The nonabelian generalisation of reciprocity asks how to read
Frobenius on the plane from a cusp form. Hasse's question asks
whether local norms are global norms. Here the cyclic theorem over
$K$ settles the second question. The link is the three-cycle.
Its trace is $-1$, and its orbit of length three forces the
divisibility condition on $v_p(b)$.
\newpage
\section{A finite Fourier calculation}

Assume again $\psi\ne\psi^\sigma$ and fix $B_0$ with $\lambda\ne1$.
We can also study the constant terms by following the origin under
the finite matrices in the theta transformation formula. In the
vector of theta series of dual cosets, only the coset containing
zero has a constant term, and that term is one. Thus it suffices to
follow the single vector $\delta_0$ and read its marked coordinates.

Put $L_I=\f I$ with form $Q_I$, write
$b_I(x,y)=Q_I(x+y)-Q_I(x)-Q_I(y)$, and let
$L_I^\#=\{x:b_I(x,L_I)\subseteq\Z\}$. On $\mathcal D_I=L_I^\#/L_I$
the values of $Q_I$ are read modulo one. A point of $S_I$ determines
a marked element $m_I$ of $\mathcal D_I$. Indeed $I\subseteq L_I^\#$ and
any two points differ by an element of $L_I$.
With $q=Q_I\bmod1$ and $b=b_I\bmod1$ the two matrices act by
\[
  (Sv)(x)=\sum_{y\in \mathcal D_I}\e(-b(x,y))v(y),\qquad
  (Tv)(x)=\e(q(x))v(x).
\]
Here $S$ is unnormalised. Put $M=|\mathcal D_I|=|d_K|F^2$.
Indeed the ideal basis changes the
determinant of the trace pairing by $(F\N I)^2$, and the normalisation
of $Q_I$ divides it by $(\N I)^2$.
The finite Fourier identities checked in Unit are
$S^2=M\rho$ and $(ST)^3=\mathcal G S^2$ with
$(\rho v)(x)=v(-x)$ and $\mathcal G=\sum_x\e(q(x))$.

\begin{proposition}
For any word $W$ in $sS,T,T^{-1}$, with the same scalar $s$ for
all classes, one has
\[
       \sum_{[I]}\psi(I)^{-1}(W\delta_0)(m_I)=0,
       \qquad \delta_0(x)={\bf1}_{x=0}.
\]
\end{proposition}
\begin{proof}
Use Lemma~\ref{pair} with $c=|d_K|F$, so that $n\equiv1\bmod M$.
Here $L_J\subseteq L_I$, $n^2 L_I\subseteq L_J$ and
$b_I=n^2b_J$ on the common rational space. Thus
\[
 L_J^\#\subseteq L_I^\#,\qquad n^2 L_I^\#\subseteq L_J^\# .
\]
For the first inclusion use $b_I(x,y)=b_J(x,n^2 y)$.
For the second use $b_J(n^2 x,y)=b_I(x,y)$.
Inclusion and multiplication by $n^2$ induce inverse maps on the
two groups, since each is killed by $M$. In a basis of $L_J$ let
$G$ be the Gram matrix of $b_J$. Since $\det G=M$, for $v\in\Z^2$ we have
\[
 M Q_J(G^{-1}v)=\tfrac M2 v^tG^{-1}v
              =\tfrac12 v^t\operatorname{adj}(G)v\in\Z .
\]
Indeed the adjugate has even diagonal. Thus $Q_I-Q_J=(n^2-1)Q_J$
is integral on $L_J^\#$. Inclusion preserves the mark since $S_J\subseteq S_I$.
A change of representative gives the isometry at the start of Section~2.

This bijection preserves $q$, hence also $b$. It fixes the origin
and intertwines the two matrices by reindexing. The marked value
is therefore unchanged by class translation. The calculation at
the end of Section~2 applies.
\end{proof}

\paragraph{Example.}
For $\f=6\OO$ in the Eisenstein integers the group has $3888$ elements.
In the basis $6,6\omega$ the form is $36(x^2-xy+y^2)$.
The inverse Gram matrix shows that $108$ kills the group
and $108Q_{\OO}$ is integral on the dual. Multiplication by
$13-3\omega$ preserves the dual since its adjoint, multiplication by
the conjugate, preserves $6\OO$. Its norm is $217=1+2\cdot108$,
so the quadratic values are unchanged and the conjugate induces the
inverse. Modulo $6$ it cycles $1,1+3\omega,-2-3\omega$.

\newpage
\section{What is checked in Unit}

The \href{https://github.com/coquand/unit}{Unit} proofs in
\texttt{output/ray-theta/unit} cover the binary argument of
Proposition~\ref{finite} on supplied data. Proposition~\ref{rank}, Section~4 and the cubic norm argument of Section~6 are on paper.

\paragraph{Residues and the cutoff.}
Given auxiliary ideals, the congruence for $n$, lattice indices,
intersection bases, shifts and changes of representative,
\texttt{RayTranslate} constructs the finite maps and proves cancellation.
The parallelogram identity gives well-defined norms on residues
even when $\N I$ shares factors with $c$.

For the estimate, the input specifies the two decompositions into
distinct translates and an equality identifying the counts with the
shifted vector lists, allowing for the origin. The proof of the interval property uses
nonnegative second differences. The box estimate follows from
injectivity. With $g=n^2 F$, $b_I'=nH_I$ and
$C_I=2g+4b_I'+2(2b_I'+1)^2$, \texttt{RayAbsolute} gives
\[
        |1-\lambda|\,w\sum_{r\bmod c}|A_r(X;c)|
          \le \Big(\sum_{[I]} C_I\Big)cs
\]
for the supplied tables of radius $b_I's$.
The absolute value and its laws are parameters. \texttt{RayBudget}
first bounds the number of terms in a signed sum of character values.

\paragraph{Ideal sums.}
From norm fibres, ray classes, generators of ray principal ideals,
units and shifted lists, Unit derives the bijection with pairs of
an ideal and a ray unit. Given the possible prime divisors above
$p$, it proves the recurrence and Euler identity without dividing by $w$.

\paragraph{Finite Fourier matrices.}
Given the binary form, an additive phase with integral kernel and
all dual classes, \texttt{RayBinary} proves perfectness by testing
the two dual basis vectors. Given linear maps of duals preserving
phase and mark and reflecting congruence, \texttt{RayFourier} proves
the word identity of Section~7. Constructing the maps and tables
from ideals, the analytic arguments, the scalar level and the
identification by reciprocity are outside the formalisation.
We make no priority claim for these results.

\end{document}